\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The automorphic space problem of Lindenstrauss and Rosenthal},
  pdfauthor={Samir Hamad},
  pdfkeywords={automorphic Banach space, scalar-plus-compact property,
    hereditary indecomposability, extension of operators}
}

\makeatletter
\renewcommand*{\@adminfootnotes}{%
  \let\@makefnmark\relax \let\@thefnmark\relax
  \@footnotetext{\@setdate}%
  \@footnotetext{\@setkeywords}%
  \@footnotetext{\@setsubjclass}%
}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\KK}{\mathcal K}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\scl}{sc}
\DeclareMathOperator{\aconv}{aconv}
\DeclareMathOperator{\Id}{Id}
\allowdisplaybreaks[1]

\title[The automorphic space problem]{The automorphic space problem of\\
  Lindenstrauss and Rosenthal}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{26 December 2026}
\keywords{Automorphic Banach space, scalar-plus-compact property,
  hereditary indecomposability, extension of operators}
\subjclass[2020]{Primary 46B03, 46B28. Secondary 46B15, 47B07}

\begin{document}

\begin{abstract}
We construct a separable infinite-dimensional $\LL_\infty$-space $X$
over either the real or the complex field such that every bounded
operator from a closed subspace of $X$ into $X$ is a compact
perturbation of a scalar multiple of the inclusion. The space $X$ is
hereditarily indecomposable and every isomorphism between its closed
subspaces extends to an automorphism of $X$. This gives a negative
answer to the question of Lindenstrauss and Rosenthal whether every
separable infinite-dimensional automorphic Banach space is isomorphic
to $c_0$ or $\ell_2$.
\end{abstract}

\maketitle

\section{Introduction}

A Banach space $X$ is \emph{automorphic} if every isomorphism between
closed subspaces of $X$ of the same codimension extends to an
automorphism of $X$. For Hilbert spaces this follows by taking
orthogonal complements. Lindenstrauss and Rosenthal \cite{LR} proved
that $c_0$ is automorphic and asked whether $c_0$ and $\ell_2$ are
the only separable infinite-dimensional examples up to isomorphism.

Throughout, $\F$ denotes $\mathbb R$ or $\mathbb C$. We write
$\iota_Y\colon Y\to X$ for the inclusion of a closed subspace and
$\LL(Y,X)$ and $\KK(Y,X)$ for the spaces of bounded and compact
linear operators, respectively.

\begin{theorem}\label{thm:main}
There is a separable infinite-dimensional $\LL_\infty$-space $X$
over $\F$ with a shrinking Schauder basis and $X^*\simeq\ell_1$
such that
\begin{equation}\label{eq:operators}
  \LL(Y,X)=\F\iota_Y+\KK(Y,X)
  \qquad\text{for every closed subspace }Y\subseteq X.
\end{equation}
The space $X$ is hereditarily indecomposable. Every isomorphism between
closed subspaces of $X$ extends to an automorphism of $X$.
In particular, $X$ is automorphic and is isomorphic to neither $c_0$
nor $\ell_2$.
\end{theorem}

Castillo, Ferenczi and Moreno \cite[Proposition~3.12]{CFM} observed
that an $\LL_\infty$-space satisfying \eqref{eq:operators} is
automorphic. They conjectured, just after that proposition, that no
hereditarily indecomposable space is automorphic.
Theorem~\ref{thm:main} also gives a counterexample to this conjecture.

Argyros and Haydon \cite{AH} constructed a hereditarily indecomposable
$\LL_\infty$-space on which every operator is a scalar multiple of the
identity plus a compact operator. On a suitable subspace of their
space there is a strictly singular noncompact operator
\cite[Proposition~10.1]{AH}. Wang and Zhu \cite{WZ} obtained
\eqref{eq:operators} for a reflexive real Banach space. We use their
idea of comparing two sequences of blocks by a single functional
chosen for the second sequence. Our construction uses triangular
coordinates of Bourgain--Delbaen type \cite{BD} and a coding of
successive functionals as in Gowers and Maurey \cite{GM}.

The key estimate is Proposition~\ref{prop:comparison}. Suppose that
$x_i$ and $y_i$ are supported on a common finite interval $I_i$, with
$I_1<I_2<\cdots$, and that
\begin{equation}\label{eq:pairs}
  \|x_i\|=1,\qquad \sup_i\|y_i\|<\infty,\qquad
  \inf_i\dist(y_i,\F x_i)>0.
\end{equation}
Then
\begin{equation}\label{eq:comparison}
  \sup_{\substack{\alpha\in c_{00}(\mathbb R)\\0\le\alpha_i\le1}}
  \frac{\big\|\sum_i\alpha_i y_i\big\|}
       {1+\big\|\sum_i\alpha_i x_i\big\|}=\infty .
\end{equation}
The $1$ in the denominator allows us to replace vectors in an
arbitrary subspace and their images by blocks with summable errors.

To prove \eqref{eq:comparison}, we choose a functional on each
selected interval which almost annihilates $x_i$ and has positive
real part on $y_i$. We combine these functionals in two steps.
An inner tree forms a group of blocks. An outer tree combines the
groups, with the size of each group determined by the roots of the
preceding ones. If a second tree uses two of the same group sizes,
it must use the very same root for the earlier of the two groups.
This is where the cancellation on the $x_i$ enters the upper estimate.

\section{The space}\label{sec:space}

\subsection{Parameters and coding}
Put $B=256$ and $\eta=2^{-24}$. For $j\ge1$ let
\[
  \begin{aligned}
    h_j&=16^j, & n_j&=B^{h_j}, & \eps_j&=4^{-j},\\
    a_j&=\tfrac12+\eps_j, & w_j&=B^{a_j-1}, &
    c_j&=n_j^{\eps_j}=B^{4^j}.
  \end{aligned}
\]
In a complete $B$-ary tree with all leaves at depth $h_j$, give each
edge weight $w_j$. The sum of the coefficients of the $n_j$ leaves is
\begin{equation}\label{eq:A}
   A_j=(Bw_j)^{h_j}=n_j^{a_j}=\sqrt{n_j}\,c_j.
\end{equation}
We will use $1/16\le w_j\le1/4$ and, for $j\ge2$,
\begin{equation}\label{eq:parameters}
   n_{j-1}=n_j^{1/16},\qquad c_{j-1}=c_j^{1/4},
   \qquad n_j^{\eps_{j+1}}=c_j^{1/4}.
\end{equation}

Inner trees have odd scale $j\ge3$. An inner tree of height $h_j$
is called a \emph{group}, and $j$ is its label. Outer trees have
even scale $s\ge2$ and have groups as their leaves. All trees are
ordered. We index the nodes by positive integers, so that each index
determines a node together with all its descendants.

Fix an injection $\sigma$ from the pairs $(s,\mathbf u)$, where $s$
is even, $s\ge2$, and $\mathbf u$ is a finite sequence of positive integers,
into the odd integers at least $3$, such that $\sigma(s,\mathbf u)$
exceeds $s$ and every entry of $\mathbf u$. Such a map is obtained
by enumerating the pairs and choosing a fresh value at each step.
For group roots $v_1<\cdots<v_{n_s}$ the prescribed labels are
\begin{equation}\label{eq:code}
   j_t=\sigma(s,(v_1,\ldots,v_{t-1})),\qquad 1\le t\le n_s.
\end{equation}

We also need the rule for a subtree. A list of group roots
$v_1<\cdots<v_m$ is \emph{admissible at scale $s$} if there are
positive integers $u_1<\cdots<u_b<v_1$, possibly none, with $b+m\le n_s$,
such that the label of $v_t$ is
\[
   \sigma(s,(u_1,\ldots,u_b,v_1,\ldots,v_{t-1})).
\]
The $u_i$ need not be group roots. Every consecutive part of an
admissible list is admissible. In the construction below each group
root exceeds its label. Thus the labels increase strictly, and each
label after the first exceeds the preceding root.

\begin{lemma}\label{lem:code}
If two admissible lists have a common label, their outer scales
coincide. At every common label except possibly the largest, the two
group roots coincide.
\end{lemma}
\begin{proof}
The largest common label determines, by injectivity of $\sigma$,
the outer scale and the entire sequence of integers preceding that
label, including the prepended integers. Each earlier common label
determines its position in that sequence, so the entries at that
position agree.
\end{proof}

\subsection{The coordinates}
Let $(d_v)$ be the unit vectors of $c_{00}(\F)$ and $(d_v^*)$ their
coordinate functionals. Write $P_I$ for restriction to an interval
$I\subseteq\N$, $P_m=P_{[1,m]}$ and $P_0=0$. We write $I<J$ if
$\max I<\min J$. Successive intervals are always disjoint.

At step $v$ we define a functional $e_v^*$, a scale $\scl(v)$ and
an interval $J_v$ ending at $v$. The support of $e_v^*$ in the
$d_u^*$ coordinates is contained in $J_v$, and the coefficient of
$d_v^*$ is one. There are four possibilities.

\smallskip
\noindent\emph{Single coordinates.}
Set $e_v^*=d_v^*$, $J_v=\{v\}$ and $\scl(v)=\infty$. These nodes
may occur in the functionals below but are never children of internal
nodes.

\smallskip
\noindent\emph{Inner leaves.}
Choose an odd $j\ge3$ and integers $j\le r<q<v$. At height zero put
\begin{equation}\label{eq:leaf}
  \scl(v)=j,\qquad J_v=(r,v],\qquad e_v^*=d_v^*+\eta f.
\end{equation}
Here $f$ is a finite sum $\sum_l b_l\phi_l$ with $\sum_l|b_l|\le1$,
where the $b_l$ are rational (Gaussian rational over $\mathbb C$)
and the $\phi_l$ belong to
\begin{equation}\label{eq:atoms}
  \mathcal A(r,q)=
   \{d_u^*:r<u\le q\}
   \ \cup\
   \{e_u^*P_I:u\le q,\ \scl(u)>r,\ I\subseteq(r,q]
                         \text{ an interval}\}.
\end{equation}
We allow $f=0$. The interval $(r,q]$ is part of the data even when
the support of $f$ is smaller.

\smallskip
\noindent\emph{Inner nodes of positive height.}
At odd scale $j\ge3$ and height $1\le\ell\le h_j$, take $B$ earlier
inner nodes $u_1,\ldots,u_B$ of scale $j$ and height $\ell-1$ with
$J_{u_1}<\cdots<J_{u_B}$. Set
\begin{equation}\label{eq:branch}
   \scl(v)=j,\qquad J_v=[\min J_{u_1},v],\qquad
   e_v^*=d_v^*+w_j\sum_{b=1}^B e_{u_b}^*.
\end{equation}

\smallskip
\noindent\emph{Outer nodes.}
At even scale $s\ge2$ and height $1\le\ell\le h_s$, use
\eqref{eq:branch} with $s$ in place of $j$, again with earlier
children on successive intervals. At height one the children are
group roots. Otherwise they are outer nodes of scale $s$ and height
$\ell-1$. The ordered list of all $B^\ell$ group roots below $v$
must be admissible at scale $s$.

\smallskip
There are only countably many finite specifications for these
choices. Fix a sequence in which each occurs infinitely often. At
step $v$ carry out the indicated choice if it is valid, and insert a
single coordinate otherwise. Once the data of a valid choice have
been fixed, it occurs at arbitrarily large indices. This determines
the whole sequence before any blocks are chosen.

The support assertion follows by induction. In particular, group
roots exceed their labels. In the expansion of any tree down to
\eqref{eq:leaf}, the intervals $(r,q]$ of the inner leaves are
successive. This holds even when an $e_u^*$ in \eqref{eq:atoms}
uses coordinates preceding $r$, because it is restricted to $I$.

\subsection{The norm and the initial sections}

\begin{lemma}\label{lem:cube}
For $x=P_mx$ one has
\begin{equation}\label{eq:cube}
   \sup_v |e_v^*(x)|\le C_0\max_{u\le m}|e_u^*(x)|,
   \qquad C_0=128.
\end{equation}
\end{lemma}
\begin{proof}
We prove the bound for $e_v^*$ by induction on $v$, simultaneously
for all $m$. By triangularity we may normalize the maximum to one.
There is nothing to prove if $v\le m$. Otherwise $d_v^*(x)=0$.

At an internal node the children ending at or before $m$ have
values of modulus at most one. Those starting after $m$ vanish on
$x$. At most one child remains, and its value is bounded by $C_0$
by induction. Thus $|e_v^*(x)|\le(B+C_0)/4\le C_0$.

At an inner leaf, for $u<v$ and any $t$, we have
$|e_u^*(P_t x)|\le C_0$. Indeed, the first $\min(t,m)$ evaluations
of $P_t x$ agree with those of $x$, so we may use the induction
hypothesis at this smaller cutoff. Hence $|e_u^*P_I(x)|\le2C_0$
for every interval $I$. This also bounds $|d_u^*(x)|$, since
$d_u^*=e_u^*P_{\{u\}}$. It follows that
$|e_v^*(x)|\le2\eta C_0$. The case of a single coordinate is immediate.
\end{proof}

Let $X$ be the completion of $c_{00}(\F)$ in the norm
\[
   \|x\|=\sup_v|e_v^*(x)|.
\]
This is a norm by Lemma~\ref{lem:cube} and triangularity. Applying
\eqref{eq:cube} to $P_mx$ gives $\|P_m\|\le C_0$, so $(d_v)$ is
a Schauder basis. We have
\begin{equation}\label{eq:D}
   \|P_I\|,\ \|d_v^*\|\le D:=2C_0,\qquad \eta D<1/2.
\end{equation}
For each $m$ the map
\begin{equation}\label{eq:cubes}
  U_m\colon P_mX\longrightarrow\ell_\infty^m,\qquad
  U_mx=(e_u^*(x))_{u=1}^m
\end{equation}
is onto, with $\|U_m\|\le1$ and $\|U_m^{-1}\|\le C_0$.

To see that $X$ is an $\LL_\infty$-space, let $E\subset X$ be
finite-dimensional and choose a bounded projection $Q$ onto $E$.
Since $P_m$ converges uniformly to the identity on the unit ball
of $E$, the maps $V_m=\Id_X+(P_m-\Id_X)Q$ converge in norm to
$\Id_X$. For large $m$ we have $\|V_m\|\|V_m^{-1}\|\le2$ and
$V_m(E)=P_m(E)$. Thus $E$ is contained in $V_m^{-1}(P_mX)$,
which is $2C_0$-isomorphic to $\ell_\infty^m$.

\section{Estimates on blocks}

A block is a vector supported on a finite interval of $(d_v)$.
Blocks are successive if their supporting intervals are successive.
For $j\ge1$ put
\[
   \HH_j=\{d_v^*:v\in\N\}\cup
     \{e_v^*P_I:\scl(v)\ge j,\ I\subseteq\N\text{ an interval}\},
   \qquad
   |x|_j=\sup_{\phi\in\HH_j}|\phi(x)|.
\]
We allow $I=\N$. In particular, $\|x\|\le |x|_1$ and
$|x|_{j+1}\le |x|_j\le D\|x\|$. We write $\aconv H$ for the
absolutely convex hull of $H$. The letter $C$ denotes a positive
constant depending only on $B,C_0$ and $\eta$. Its value may change
from one occurrence to the next.

\begin{lemma}\label{lem:blocks}
For successive blocks $x_1,\ldots,x_n$ of norm at most one,
\[
   \left|\sum_{i=1}^n x_i\right|_j\le C n^{a_j}
   \qquad(j\ge1).
\]
\end{lemma}
\begin{proof}
Write $x=\sum_i x_i$. We estimate $e_v^*P_I(x)$ for $\scl(v)\ge j$.
Start with the interval $I\cap J_v$. Whenever the current interval
meets at most one block interval, the corresponding value has modulus
at most $D$, and we stop on that branch. A coordinate $d_u^*$ also
costs at most $D$ and requires no further expansion.

Otherwise expand the node by \eqref{eq:branch} or \eqref{eq:leaf}.
In the latter case use
\[
  |f(P_I x)|\le \max_l|\phi_l(P_I x)|
\]
for the atoms of $f$, keeping just one maximizing atom if $f\ne0$.
At each step intersect the interval of a child with the interval
inherited from its parent and with any further restriction on the
atom. The intervals at a given depth are disjoint. Scales do not
decrease along a branch, by \eqref{eq:atoms} and the choice of
the group labels. Thus every edge has weight at most $w_j$, including
the edges of weight $\eta$. The indices decrease strictly, so this
process terminates.

At depth $\ell$ there are at most $B^\ell$ nodes. At most $n-1$
of them can be expanded, since an interval meeting two blocks
contains the right endpoint of a block interval other than the last.
At each expanded node the coordinate term and all children at which
we stop contribute at most $(B+1)D$ times the weight of the path to
that node. Including the possibility of stopping at the root gives
\[
  |e_v^*P_I(x)|
  \le D+(B+1)D\sum_{\ell\ge0}\min\{B^\ell,n\}w_j^\ell
  \le C n^{a_j}.
\]
For the last inequality split the sum at $\lfloor\log_B n\rfloor$
and use $Bw_j=B^{a_j}\ge16$ and $w_j\le1/4$.
\end{proof}

\begin{corollary}\label{cor:dual}
The basis $(d_v)$ is shrinking and $(e_v^*)$ is a basis of $X^*$
equivalent to the unit vector basis of $\ell_1$.
\end{corollary}
\begin{proof}
If a functional $x^*\in X^*$ did not tend to zero in norm on the
tails of the basis, we could choose successive unit blocks $x_i$,
multiplying each by a scalar of modulus one, so that
$\operatorname{Re}x^*(x_i)\ge\delta>0$. Lemma~\ref{lem:blocks}
would give $n\delta\le C\|x^*\|n^{3/4}$ for every $n$. Thus
$P_m^*x^*\to x^*$ in norm, since $\|\Id_X-P_m\|\le1+C_0$.
By triangularity the spans of the first $m$ functionals of $(d_v^*)$
and $(e_v^*)$ coincide. Moreover,
\[
  C_0^{-1}\sum_{v=1}^m|\alpha_v|
  \le \left\|\sum_{v=1}^m\alpha_v e_v^*\right\|
  \le \sum_{v=1}^m|\alpha_v|.
\]
For the lower bound apply the functional to $U_m^{-1}(\theta_v)_{v=1}^m$,
where $|\theta_v|=1$ and $\alpha_v\theta_v=|\alpha_v|$.
\end{proof}

\subsection{Separation on successive intervals}

\begin{lemma}\label{lem:detect}
Every sequence of successive unit blocks has a subsequence $(z_i)$
for which there are $\kappa>0$ and $\phi_i\in\HH_i$ with
$|\phi_i(z_i)|\ge\kappa$ for all $i$.
\end{lemma}
\begin{proof}
Denote the original blocks by $u_i$ and their intervals by $I_i$.
Choose $v_i$ with $|e_{v_i}^*(u_i)|\ge3/4$. If the scales have a
subsequence tending to infinity, the conclusion follows at once.
Otherwise we may pass to a subsequence of constant finite scale and
height.

For outer nodes expand down to their group roots. The number of
groups is fixed. Passing to a further subsequence,
we may suppose that the label in each position is constant or tends
to infinity. Keep the evaluations at the latter positions and expand
the groups of constant label down to \eqref{eq:leaf}. If the $v_i$
are inner nodes, simply expand each of them down to \eqref{eq:leaf}.

We now have at most $K$ terms, with $K$ independent of $i$, counting
each $\eta f$ as one term. All path weights are at most one. Fix
$R\in\N$. For large $i$ the unexpanded group evaluations belong to
$\HH_R$, and $\min I_i\ge R$. Among the intervals $(r,q]$ meeting
$I_i$, at most one has $r<\min I_i$. Its term has modulus at most
$\eta D$. All the other contributing leaves have $r\ge R$, so their
functionals $f$ belong to $\aconv\HH_R$. Hence
\[
   \tfrac34\le \eta D+K|u_i|_R
   \qquad\text{for all sufficiently large $i$.}
\]
Taking $R=1,2,\ldots$ in turn and choosing the indices successively
proves the assertion, with $\kappa=(3/4-\eta D)/(2K)$.
\end{proof}

\begin{lemma}\label{lem:separate}
Suppose $(x_i,y_i)$ satisfy \eqref{eq:pairs} on successive common
intervals $I_i$. There are a subsequence and $b>0$ such that, for
each integer $r\ge3$ and $\rho>0$, every sufficiently late pair in
this subsequence admits a functional $f$ supported on $I_i$, of the
form allowed in \eqref{eq:leaf} for some $q\ge\max I_i$, with
\[
   |f(x_i)|<\rho,\qquad \operatorname{Re} f(y_i)\ge b .
\]
\end{lemma}
\begin{proof}
Put $\delta=\inf_i\dist(y_i,\F x_i)>0$. By Lemma~\ref{lem:detect},
after passing to a subsequence we have $\phi_i\in\HH_i$ with
$|\phi_i(x_i)|\ge\kappa>0$. Set
\[
   u_i=y_i-\frac{\phi_i(y_i)}{\phi_i(x_i)}x_i .
\]
Since $\|u_i\|\ge\delta$, the same lemma applied to $u_i/\|u_i\|$
gives, on a further subsequence, $\psi_i\in\HH_i$ with
$|\psi_i(u_i)|\ge\kappa'\delta$ for some $\kappa'>0$.
We may relabel both sequences since the families $\HH_i$ decrease.

The functional
\[
   g_i=\psi_i-\frac{\psi_i(x_i)}{\phi_i(x_i)}\phi_i
\]
satisfies $g_i(x_i)=0$ and $g_i(y_i)=\psi_i(u_i)$. The sum of the
moduli of its coefficients is at most $H=1+D/\kappa$. Choose
$|\theta_i|=1$ so that $\theta_i g_i(y_i)=|g_i(y_i)|$. Then
$\theta_i g_i/(2H)$ takes the value zero on $x_i$ and a real value
at least $2b=\kappa'\delta/(2H)$ on $y_i$. The sum of the moduli of
its two coefficients is at most $1/2$.

Fix $r$ and $\rho$. For $i>r$ with $\min I_i>r$, restrict both atoms
to $I_i$. This preserves their values on the pair. After zero terms
are dropped, the atoms belong to $\mathcal A(r,q)$ as soon as $q$
covers $I_i$ and both evaluation indices. Approximate the two
coefficients by rationals (Gaussian rationals over $\mathbb C$),
keeping the sum of their moduli at most one and changing both values
by less than $\min\{\rho,b\}$. This gives the required $f$.
\end{proof}

\section{Averages and the comparison of block sequences}

\subsection{An estimate at one scale}
We first estimate an average without any coding assumption on its
blocks. The estimate applies both to a group and to the outer average
of a sequence of groups.

\begin{lemma}\label{lem:average}
Let $j\ge2$ and let $x_1,\ldots,x_{n_j}$ be successive blocks of
norm at most one supported in an interval $L$ with $\min L>j$. Put
\[
   z=\frac1{A_j}\sum_{i=1}^{n_j}x_i .
\]
Then $\|z\|\le C$, and
\begin{equation}\label{eq:high}
   |z|_j\le C,\qquad |z|_{j+1}\le C c_j^{-3/4}.
\end{equation}
For nodes of scale below $j$ the following estimates hold.
\begin{enumerate}
\item[\rm (i)] If $v$ is an inner node of scale $k<j$ and height
$d$, then
\begin{equation}\label{eq:inner}
   |e_v^*(z)|\le C c_j^{-1/2}+\eta D w_k^d\|z\|.
\end{equation}
\item[\rm (ii)] If $v$ is an outer node of scale $p<j$ and height
$\ell$, at most one group below $v$ has label at most $j$ and
interval meeting $L$. Denoting its root by $u$, we have
\begin{equation}\label{eq:outer}
   |e_v^*(z)|\le C c_j^{-1/2}+w_p^\ell |e_u^*(z)|,
\end{equation}
where the last term is omitted if there is no such group.
\end{enumerate}
In particular, for even $j$,
\begin{equation}\label{eq:even}
   \sup_{\scl(v)\ne j}|e_v^*(z)|
      \le C c_j^{-1/2}+\eta D\|z\|.
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:blocks} gives \eqref{eq:high}, since
$n_j^{a_j}=A_j$ and $n_j^{a_{j+1}}/A_j=c_j^{-3/4}$.

We record a bound for disjoint intervals. Suppose $p<j$,
$0\le\ell\le h_p$ and $\phi_1,\ldots,\phi_m\in\aconv\HH_{j+1}$
are supported on successive intervals $E_1,\ldots,E_m$, with
$m\le B^\ell$. Then
\begin{equation}\label{eq:disjoint}
   w_p^\ell\sum_{b=1}^m|\phi_b(z)|\le C c_j^{-1/2}.
\end{equation}
Indeed, let $b_i$ be the number of block intervals meeting $E_i$.
In the ordered list of nonempty intersections, at least one of the
two interval indices increases at each step. Hence
$\sum_i b_i\le n_j+m\le2n_j$. Omitting the blocks missed by $E_i$
and applying Lemma~\ref{lem:blocks} with $a=a_{j+1}$ gives
\[
 \begin{aligned}
    w_p^\ell\sum_{i=1}^m|\phi_i(z)|
     &\le \frac{Cw_p^\ell}{A_j}\sum_{i=1}^m b_i^a
      \le \frac{Cw_p^\ell B^{\ell(1-a)}(2n_j)^a}{A_j}\\
     &\le C c_p c_j^{-3/4}\le C c_j^{-1/2}.
 \end{aligned}
\]
Here we used H\"older's inequality,
$w_p^\ell B^{\ell/2}=B^{\ell\eps_p}\le c_p$ and
\eqref{eq:parameters}.

Also $|d_u^*(z)|\le D/A_j$ for every $u$, since at most one block
contains $u$. A tree of scale $p<j$ and height at most $h_p$ has
fewer than $2n_{j-1}$ nodes before any further expansion of its
leaves. All its coordinate terms together are therefore bounded by
\begin{equation}\label{eq:coordinates}
    2D\,\frac{n_{j-1}}{A_j}
     =2D\,n_j^{-7/16}c_j^{-1}\le 2D c_j^{-1/2}.
\end{equation}

For (i), expand to the $B^d$ inner leaves, including their coordinate
terms in \eqref{eq:coordinates}. The remaining terms are
$\eta w_k^d f$, with $f$ supported in $(r,q]$. Those with
$q<\min L$ vanish. For $r\ge\min L$ we have $f\in\aconv\HH_{j+1}$,
so \eqref{eq:disjoint} applies to their sum. At most one interval
satisfies $r<\min L\le q$. Its contribution is at most
$\eta w_k^d D\|z\|$. This proves \eqref{eq:inner}, also for $d=0$.

For (ii), expand the outer tree down to its group roots. The
coordinate terms satisfy \eqref{eq:coordinates}. The groups with
labels greater than $j$ satisfy \eqref{eq:disjoint}, with the
intervals of their roots. As soon as a group interval meets $L$,
its root index is at least $\min L>j$. All subsequent labels exceed
that index. This proves the uniqueness assertion and \eqref{eq:outer}.

If the group left in \eqref{eq:outer} has label $j$, its value is
bounded by \eqref{eq:high}. If its label is smaller, apply
\eqref{eq:inner} to it. Together these estimates give
$\|z\|\le C+\eta D\|z\|$, whence $\|z\|\le C$ by \eqref{eq:D}.
For even $j$ no group has label $j$. For all scales other than $j$
we may therefore retain the factor $c_j^{-1/2}$ in the first term,
as asserted in \eqref{eq:even}.
\end{proof}

\subsection{The estimate for a full list}
Fix an even $s\ge2$ and put $T=n_s$. Let $v_1,\ldots,v_T$ be group
roots with labels $j_t$ given by \eqref{eq:code}. On successive
intervals $L_1<\cdots<L_T$ with $\min L_t>j_t$, form the averages
\begin{equation}\label{eq:averages}
  z_t=\frac1{A_{j_t}}\sum_{i=1}^{n_{j_t}}x_{t,i},
  \qquad z=\sum_{t=1}^T z_t,
\end{equation}
where the $x_{t,i}$ are successive blocks of norm at most one in
$L_t$.

\begin{proposition}\label{prop:list}
If the averages in \eqref{eq:averages} satisfy $|e_{v_t}^*(z_t)|\le 1/T$
for $1\le t\le T$, then
\[
   \|z\|\le C A_s c_s^{-1/2}.
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:average} there is an absolute constant $M$ with
$\|z_t\|\le M$ for every $t$. Apply \eqref{eq:even} at scale $s$
to the $n_s$ successive blocks $z_t/M$. Their normalized sum is
$z/(M A_s)$, and $\min L_1>j_1>s$. Thus
\begin{equation}\label{eq:away}
   \sup_{\scl(v)\ne s}|e_v^*(z)|
      \le C A_s c_s^{-1/2}+\eta D\|z\|.
\end{equation}

It remains to consider an arbitrary outer node $v$ of scale $s$
and height $\ell\le h_s$. Apply \eqref{eq:outer} to each $z_t$ at
scale $j_t$. The first terms in that estimate have bounded sum,
since the labels $j_t$ are distinct and $\sum_{j\ge3}c_j^{-1/2}<\infty$.
For each $t$ there is at most one remaining group. Write $u$ for
its root and $k$ for its label, so that $s<k\le j_t$.

If $k<j_t$, the group has full height $h_k$, even when the outer
node $v$ has height less than $h_s$. By \eqref{eq:inner},
\[
  w_s^\ell |e_u^*(z_t)|
     \le C c_{j_t}^{-1/2}+C w_k^{h_k}.
\]
The second terms have sum at most
\[
   C n_s\sup_{k>s}w_k^{h_k}
      \le C n_s B^{-h_{s+1}/4}=C n_s^{-3}.
\]
If $k=j_t$, the label is common to the list below $v$ and the
prescribed list. By Lemma~\ref{lem:code} we have $u=v_t$ with at
most one exception. The prescribed evaluations contribute at most
$T/T=1$ in all, and the exceptional one contributes at most $M$.

It follows that $\sup_{\scl(v)=s}|e_v^*(z)|\le C$. Combining this
with \eqref{eq:away} and using $\eta D<1/2$ proves the assertion.
\end{proof}

\subsection{Choice of the tree}

\begin{proposition}\label{prop:comparison}
Let $(x_i,y_i)$ satisfy \eqref{eq:pairs} on successive common
intervals. There is $b>0$ such that for every even $s\ge2$ one can
choose finitely supported coefficients $0\le\alpha_i\le1$ with
\[
   \left\|\sum_i\alpha_i x_i\right\|\le C A_s c_s^{-1/2},
   \qquad
   \left\|\sum_i\alpha_i y_i\right\|\ge\eta b A_s.
\]
In particular, \eqref{eq:comparison} holds.
\end{proposition}
\begin{proof}
Pass to the subsequence of Lemma~\ref{lem:separate} and fix $s$.
Put $T=n_s$. We choose an outer tree of height $h_s$ from the
nodes already constructed. We proceed from left to right, completing
each subtree, including its root, before starting its next sibling.

Once the first $t-1$ groups have been completed, their root indices
determine $j=j_t$ by \eqref{eq:code}. We choose a full inner tree of
height $h_j$ in the same order and denote its root by $v_t$.
For each leaf first choose $r\ge j$ greater than every index chosen
so far. Next take a fresh
pair $(x_i,y_i)$ with $\min I_i>r$ and a functional $f_i$ supplied
by Lemma~\ref{lem:separate} such that
\[
   |f_i(x_i)|<1/T,\qquad \operatorname{Re}f_i(y_i)\ge b .
\]
Having fixed $q$ as in that lemma, choose a leaf with these data
at an index greater than $q$. After the last of any $B$ siblings
has been chosen, choose their parent at a later index before
continuing. The intervals of siblings are successive. For each outer
parent the earlier groups preceding its descendants supply the
prepended indices in the admissibility condition.

Each choice is possible by the enumeration in Section~\ref{sec:space}.
There are finitely many groups, and each requires only finitely many
choices once its label is known. The indices of the chosen nodes,
down to the inner leaves, lie outside all selected pair intervals.
Each such index follows the pairs already used and precedes every
pair used later.

Let $E_t$ be the set of indices of the pairs in group $t$ and $L_t$
the smallest interval containing their intervals. Then
$L_t\subseteq J_{v_t}$ and $\min L_t>j_t$. Put
\[
   z_t=\frac1{A_{j_t}}\sum_{i\in E_t}x_i,\qquad
   z'_t=\frac1{A_{j_t}}\sum_{i\in E_t}y_i .
\]
All coordinate terms of the chosen tree outside the $f_i$ vanish on
these vectors, and each $f_i$ acts only on its own pair. Using
$w_j^{h_j}/A_j=1/n_j$ from \eqref{eq:A}, we obtain
\[
   e_{v_t}^*(z_t)=\frac{\eta}{n_{j_t}}\sum_{i\in E_t}f_i(x_i),
   \qquad
   e_{v_t}^*(z'_t)=\frac{\eta}{n_{j_t}}\sum_{i\in E_t}f_i(y_i).
\]
Thus $|e_{v_t}^*(z_t)|\le\eta/T$ and
$\operatorname{Re}e_{v_t}^*(z'_t)\ge\eta b$. Proposition~\ref{prop:list}
gives the upper bound for $\|\sum_t z_t\|$. At the outer root $v$,
disjointness of the group intervals gives
\[
  \left\|\sum_{t=1}^T z'_t\right\|
   \ge \operatorname{Re}e_v^*\left(\sum_{t=1}^T z'_t\right)
   = w_s^{h_s}\sum_{t=1}^T\operatorname{Re}e_{v_t}^*(z'_t)
   \ge \eta b A_s.
\]
Take $\alpha_i=A_{j_t}^{-1}$ for $i\in E_t$ and zero otherwise.
Since $A_s^{-1}+C c_s^{-1/2}\to0$, the ratios in
\eqref{eq:comparison} are unbounded.
\end{proof}

\section{Operators on subspaces}

\begin{lemma}\label{lem:scalar}
Let $Y$ be a closed subspace of $X$ and $S\in\LL(Y,X)$. There is
a scalar $\lambda\in\F$ such that $S-\lambda\iota_Y$ is compact.
\end{lemma}
\begin{proof}
We may assume that $Y$ is infinite-dimensional. For $m\ge0$ put
\[
  Y_m=\{u\in Y:P_mu=P_mSu=0\},\qquad
  \gamma_m=\sup_{\substack{u\in Y_m\\\|u\|=1}}\dist(Su,\F u).
\]
The $Y_m$ are decreasing closed subspaces of finite codimension in
$Y$. We first show that $\gamma_m\to0$.

Otherwise there is $\delta>0$ with $\gamma_m>2\delta$ for every
$m$. Given $m$, choose a unit vector $u\in Y_m$ with
$\dist(Su,\F u)>2\delta$. For $m'>m$ sufficiently large the vectors
\[
   x=\frac{P_{m'}u}{\|P_{m'}u\|},\qquad
   y=\frac{P_{m'}Su}{\|P_{m'}u\|}
\]
are supported on $(m,m']$ and are arbitrarily close to $u$ and $Su$,
respectively. In particular we may ensure that $\|y\|\le\|S\|+1$
and $\dist(y,\F x)>\delta$. Indeed, in computing the distance one
may restrict the scalar to the disk of radius $2(\|S\|+1)$, since
$\|x\|=1$.

Repeating the construction after each new cutoff, with summable
errors, gives pairs satisfying \eqref{eq:pairs} and unit vectors
$u_i\in Y$ for which
\[
  C_S:=\sum_i\big(\|S\|\|x_i-u_i\|+\|y_i-Su_i\|\big)<\infty .
\]
For every finitely supported $(\alpha_i)$ with $0\le\alpha_i\le1$,
\[
   \left\|\sum_i\alpha_i y_i\right\|
     \le \|S\|\left\|\sum_i\alpha_i x_i\right\|+C_S .
\]
This contradicts \eqref{eq:comparison} and proves that $\gamma_m\to0$.

Fix $m$. For each nonzero $x\in Y_m$ choose a best approximating
scalar $\lambda_x$, so that
$\|Sx-\lambda_x x\|\le\gamma_m\|x\|$. Let $x,y$ be unit vectors in
$Y_m$. Choose norm-one functionals $x^*,y^*$ on $X$ with
$x^*(x)=y^*(y)=1$, and take a unit vector
$u\in Y_m\cap\ker x^*\cap\ker y^*$. By linearity,
\[
   \|(\lambda_x-\lambda_{x+u})x+
        (\lambda_u-\lambda_{x+u})u\|\le4\gamma_m .
\]
Applying $x^*$ bounds $|\lambda_x-\lambda_{x+u}|$ by $4\gamma_m$.
It follows that $|\lambda_u-\lambda_{x+u}|\le8\gamma_m$ and hence
$|\lambda_x-\lambda_u|\le12\gamma_m$. The same argument for $y$
gives $|\lambda_x-\lambda_y|\le24\gamma_m$. Fixing one of the unit
vectors, we obtain a scalar $\lambda_m$ with
\[
  \big\|(S-\lambda_m\iota_Y)|_{Y_m}\big\|\le25\gamma_m .
\]
For $n\ge m$, restriction to $Y_n$ gives
$|\lambda_n-\lambda_m|\le25(\gamma_n+\gamma_m)$. Thus
$\lambda_m\to\lambda$ and $K=S-\lambda\iota_Y$ satisfies
$\|K|_{Y_m}\|\to0$.

To prove compactness, fix $\eps>0$ and choose $m$ with
$\|K|_{Y_m}\|<\eps$. Since $Y/Y_m$ is finite-dimensional, there
are $u_1,\ldots,u_N$ in the unit ball $B_Y$ such that for every
$u\in B_Y$ some $i$ satisfies $\dist(u-u_i,Y_m)<\eps$. Choose
$w\in Y_m$ with $\|u-u_i-w\|<\eps$. Then
\[
   \|Ku-Ku_i\|\le\eps\|K\|+(2+\eps)\eps .
\]
Thus $K(B_Y)$ is totally bounded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The construction and Corollary~\ref{cor:dual} give the asserted
properties of the basis, the initial sections and the dual.
Lemma~\ref{lem:scalar} proves \eqref{eq:operators}. If a closed
subspace $Y$ were a topological direct sum of two infinite-dimensional
subspaces, it would admit a bounded projection $P$ with infinite-dimensional
range and kernel. In the representation $\iota_Y P=\lambda\iota_Y+K$,
restriction to the range forces $\lambda=1$ and restriction to the
kernel forces $\lambda=0$. Indeed, the inclusion of an infinite-dimensional
closed subspace is never compact. This proves hereditary
indecomposability and excludes both $c_0$ and $\ell_2$.

We give the extension argument for completeness. First let
$K\colon Y\to X$ be compact. The projections $P_m$ converge uniformly
to the identity on the closure of $K(B_Y)$. Choose
$0=m_0<m_1<\cdots$ with $\|K-P_{m_i}K\|\le2^{-i}$ for $i\ge1$.
Then
\[
  K=\sum_{i=1}^{\infty}K_i,\qquad
  K_i=(P_{m_i}-P_{m_{i-1}})K,\qquad \sum_i\|K_i\|<\infty .
\]
Extend the coordinates of $U_{m_i}K_i$ to $X$ by Hahn--Banach.
Composing with $U_{m_i}^{-1}$ gives a finite-rank extension of $K_i$
of norm at most $C_0\|K_i\|$ by \eqref{eq:cubes}. Their sum is a
compact extension $\widetilde K\colon X\to X$ of $K$.

Now let $S\colon Y\to Z$ be an isomorphism between closed subspaces
of $X$. Viewing $S$ as a map into $X$, write
$S=\lambda\iota_Y+K$ with $K$ compact and $\lambda\ne0$. Indeed, if
$Y$ is infinite-dimensional, $S$ is bounded below and cannot be
compact. If $Y$ is finite-dimensional, take $\lambda=1$.

The operator $A=\lambda\Id_X+\widetilde K$ extends $S$ and is
Fredholm of index zero. Thus $N=\ker A$ is finite-dimensional and
$A(X)$ is closed with a complement $W$ of dimension $\dim N$.
Since $N\cap Y=\{0\}$, there is a bounded projection $Q$ onto $N$
vanishing on $Y$. To obtain it, extend the coordinates of the
projection $Y\oplus N\to N$ by Hahn--Banach. This projection is
bounded because $Y$ is closed and $N$ is finite-dimensional.
Choose an isomorphism $J\colon N\to W$. With respect to
\[
   X=\ker Q\oplus N,\qquad X=A(X)\oplus W,
\]
the operator $A+JQ$ acts as the isomorphism $A|_{\ker Q}$ on the
first summand and as $J$ on the second. It is the required
automorphism, with no restriction on the codimensions of $Y$ and $Z$.
\end{proof}

\section*{Acknowledgment}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to
providing the initial prompts and the follow-up prompts needed to obtain
a complete solution. The author contributed no original mathematical
work or text.


\begin{thebibliography}{9}

\bibitem{AH}
S.~A. Argyros and R.~G. Haydon,
\href{https://doi.org/10.1007/s11511-011-0058-y}{\emph{A hereditarily
indecomposable $\LL_\infty$-space that solves the scalar-plus-compact
problem}}, Acta Math. \textbf{206} (2011), 1--54.

\bibitem{BD}
J. Bourgain and F. Delbaen,
\href{https://doi.org/10.1007/BF02414188}{\emph{A class of special
$\LL_\infty$ spaces}}, Acta Math. \textbf{145} (1980), 155--176.

\bibitem{CFM}
J.~M.~F. Castillo, V. Ferenczi and Y. Moreno,
\href{https://doi.org/10.1016/j.jmaa.2013.08.053}{\emph{On uniformly
finitely extensible Banach spaces}}, J. Math. Anal. Appl.
\textbf{410} (2014), 670--686.

\bibitem{GM}
W.~T. Gowers and B. Maurey,
\href{https://doi.org/10.1090/S0894-0347-1993-1201238-0}{\emph{The
unconditional basic sequence problem}}, J. Amer. Math. Soc.
\textbf{6} (1993), 851--874.

\bibitem{LR}
J. Lindenstrauss and H.~P. Rosenthal,
\href{https://doi.org/10.1007/BF02787616}{\emph{Automorphisms in
$c_0$, $\ell_1$ and $m$}}, Israel J. Math. \textbf{7} (1969), 227--239.

\bibitem{WZ}
P. Wang and Z. Zhu, \emph{Reflexive Banach space with scalar-plus-compact
property}, preprint (2026), \href{https://arxiv.org/abs/2612.20780v1}
{arXiv:2612.20780v1 [math.FA]}.

\end{thebibliography}
\end{document}